\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{microtype,needspace,enumitem}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sobolev inextendibility and twist rigidity in \(T^2\) symmetry}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdfsubject={Mathematical relativity. 16 December 2026},
  pdftitle={Sobolev Inextendibility and Connection Concentration in T2-Symmetric Vacuum Spacetimes},
  pdfkeywords={Sobolev inextendibility, vacuum Einstein equations, Killing fields, twist constants, capacity}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}

\allowdisplaybreaks[2]
\begin{document}
\title{Sobolev Inextendibility and Connection Concentration\\
in \(T^2\)-Symmetric Vacuum Spacetimes}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{\small  16 December 2026}
\maketitle
\begin{abstract}
We study extensions of the maximal globally hyperbolic development of smooth periodic \(T^2\)-symmetric vacuum data on \(T^3\) with nonzero twist, excluding flat Kasner. We show that no continuous nondegenerate Lorentzian extension has metric coefficients in \(W^{1,4}_{\mathrm{loc}}\). The extension need not preserve the symmetry. The main local result recovers both twist constraints on an achronal boundary graph when the Killing fields have only measurable traces. A flux argument gives tangency, and estimates on thin layers permit tangential differentiation in the two twist identities after truncation in the field variables. To control the generators we estimate their metric duals by a Riesz potential of the symmetric gradient. For a hypothetical extension with locally square-integrable connection on the original side, we obtain a necessary concentration condition at every accessible boundary graph. Every sufficiently small collar of scale \(d\) contains a compact set of positive Newtonian capacity on which the connection exceeds a fixed multiple of \(d^{-1}\) in norm and its energy is bounded below by a positive multiple of the capacity. This condition also excludes a class of connections beyond \(L^4\), but leaves the general square-integrable case open.
\end{abstract}


\section{Introduction}
The classical boundary argument for a torus action transports Killing fields using curvature. For a continuous metric with weak first derivatives there need be no curvature bound, and the generators need not have pointwise limits at every boundary point. One must control the fields from the smooth side and detect their conserved twists without taking traces of their derivatives.

\begin{theorem}[Sobolev inextendibility]\label{thm:main}
Let \((M,g)\) be the maximal globally hyperbolic development of smooth periodic \(T^2\)-symmetric vacuum data on \(T^3\) with spacelike two-torus orbits, zero cosmological constant and at least one nonzero twist constant. Assume that the development is not flat Kasner. There is no proper Lorentzian extension with continuous nondegenerate metric in \(W^{1,4}_{\mathrm{loc}}\). In particular there is no locally Lipschitz extension.
\end{theorem}

An extension consists of a smooth isometric embedding onto a proper open subset of a connected Hausdorff smooth manifold of the same dimension. We identify \(M\) with its image. We impose no field equations or symmetries outside it. A continuous representative of the metric is part of the hypothesis at exponent four.

The proof gives more information when the interior Christoffel symbols \(\Gamma\) are only square integrable up to a boundary graph. For an open set \(U\) in the smooth side of a fixed graph chart put
\begin{equation}\label{eq:capacity-form}
 \mathfrak m(U)=\sup_{\substack{\varphi\in C_c^\infty(\mathbb R^4)\\\varphi\ne0}}
 \frac{\displaystyle\int_U |\Gamma|^2|\varphi|^2\dd^4x}
 {\displaystyle\int_{\mathbb R^4}|\partial\varphi|^2\dd^4x}.
\end{equation}
Here $|\Gamma|$ is the Euclidean norm of the coordinate array, and the test functions use the ambient Euclidean coordinates. This is the squared multiplier norm from the homogeneous Sobolev space $\dot H^1(\mathbb R^4)$ to $L^2(U)$; it is invariant under the dimensional rescaling of a connection. No boundary conditions on the Killing fields are built into this definition. Classical capacitary characterizations of such multipliers are discussed in \cite{mazya-sobolev,mazya-verbitsky-energy}. We will use only the elementary estimates proved below.

Theorem~\ref{thm:capacity-concentration} shows that \(\mathfrak m\) must stay bounded away from zero on shrinking collars about each graph point. This applies in both time directions. Four is the scale-invariant Lebesgue exponent for this multiplier estimate in dimension four. We do not claim it is the sharp exponent for extendibility.

\paragraph{Geometric background.}
Berger, Chru\'sciel, Isenberg and Moncrief \cite{bcim} established global areal foliations. The range theorem of Isenberg and Weaver \cite[Theorem~1]{iw} gives \(0<R<\infty\) for the orbit area in our class. Dafermos and Rendall used Killing transport to exclude extensions in the expanding direction at \(C^2\) regularity \cite{dafermosrendall-expansion}. Their work on collisionless matter treats zero-area horizons and uses uniqueness of a zero-twist combination on the regular vacuum portion \cite[Sections~5--6, especially Proposition~6.2]{dafermosrendall-scc}. The twist-free Gowdy problem has different hypotheses \cite{gowdy}.

Sbierski developed holonomy obstructions to locally Lipschitz extensions \cite{holonomy}. We use his continuous-metric boundary charts \cite{sbierski-original,sbierski-boundary}. Cameron and Sbierski \cite{cameron} treat weak null singularities under spherical symmetry, including symmetry of the extension. In torus symmetry, Le Floch and LeFloch \cite{lefloch} study evolution and stability with square-integrable connection. Here the original spacetime is smooth, and the integrability question concerns its approach to a boundary where no torus action is assumed.

\paragraph{Method and contribution.}
Pointwise potential estimates for the symmetric gradient and Korn inequalities are classical. Compare Cianchi and Maz'ya \cite[Theorem~2.1]{cianchi} for an estimate involving boundary data and Diening, R\r{u}\v{z}i\v{c}ka and Schumacher \cite[Theorem~5.17]{korn-john} for Korn's inequality. Section~\ref{sec:estimates} uses an interior ball in place of boundary control. The capacity criterion in Section~\ref{sec:capacity} belongs to classical Sobolev multiplier theory \cite{mazya-sobolev,mazya-verbitsky-energy}.

The geometric step is Theorem~\ref{thm:field-energy-twist}. We test the two twist identities on thin layers. A contraction with the adjugate of the orbit Gram matrix first identifies the limiting null direction with the kernel of the conserved twist pair. In a fixed basis adapted to this kernel a mixed Gram entry has zero trace. Its tangential derivative then tests the remaining twist. The identities involve no division by an orbit length and require no differentiable boundary frame.

\section{Boundary charts and the orbit area}
We use signature \((-+++)\). Fix commuting generators \(X,Y\) with spacelike orbits normalized so that
\begin{equation}\label{eq:twists}
 F=g(X,X)g(Y,Y)-g(X,Y)^2=R^2,\qquad
 \tau_V=\varepsilon_{\mu\nu\rho\sigma}X^\mu Y^\nu\nabla^\rho V^\sigma
 \quad(V=X,Y).
\end{equation}
The twists are constant in vacuum \cite{bcim,iw}. For either generator \(V\), the one-form \( *(V^\flat\wedge\dd V^\flat)\) is closed in vacuum by the Killing curvature identity and invariant under the other generator. Cartan's formula gives constancy of its contraction with that generator, which up to sign is \(\tau_V\). A constant invertible change of basis \(P\) multiplies \(F\) by \((\det P)^2\) and sends the twist column to \((\det P)P\tau\). Fix an orientation locally.

\begin{lemma}[Accessible graphs]\label{lem:graphs}
Any continuous nondegenerate extension in the setting of Theorem~\ref{thm:main} has an accessible past or future boundary point. About each such point there is a chart with a locally achronal Lipschitz graph \(t=f(z)\), \(z\in\R^3\), disjoint from \(M\), with the entire side \(t>f(z)\) in \(M\). Reversing the chart time for a future graph, we have
\[
 \lim_{a\downarrow0} F(f(z)+a,z)=
 \begin{cases}0 &\text{at a past graph},\\+\infty&\text{at a future graph}.\end{cases}
\]
\end{lemma}
\begin{proof}
Accessibility means arrival by a smooth timelike curve that is timelike even at its endpoint, with the preceding segment in \(M\). The open image has nonempty boundary by connectedness. Near a boundary point \(p\), choose a common local timelike future point \(q\) of \(p\) and a nearby interior point \(r\), using straight timelike segments in a small coordinate box. If \(q\) is outside, follow the segment from \(r\) to \(q\). Otherwise follow that from \(q\) to \(p\). Stop at the first exit. The interior segment has a definite time direction in \(M\).

Apply \cite[Definition~2.2, Proposition~2.3 and Remark~2.6(2)]{sbierski-boundary}, reversing time as necessary. The central vertical may be aligned with the accessing curve, and all verticals in the connected collar have the corresponding time direction. Orient \(M\) so that \(R\) increases to the future. By \cite{bcim,iw} the areal coordinates cover \((0,\infty)\times T^3\), with timelike area gradient. A vertical curve approaching the graph has monotone \(R\). A finite positive limit would trap a tail in a compact areal slab. Its image is closed in the Hausdorff extension and cannot contain a boundary endpoint. This proves both limits.
\end{proof}

The nonflat assumption is needed for the area range. In flat Kasner with metric \(-\dd t^2+t^2\dd\theta^2+\dd y^2+\dd z^2\), the pair \(\partial_\theta+\partial_y,\partial_z\) gives \(F=1+t^2\) and a nonzero twist. Throughout, one-sided integrals and derivatives are taken on the original smooth side. Shrinking the chart, \(g,g^{-1}\) are uniformly bounded and metric compatibility gives
\begin{equation}\label{eq:metric}
 |\partial g|+|\partial g^{-1}|\le C_g|\Gamma|,\qquad
 |\Gamma|\le C_g|\partial g| .
\end{equation}
Flattening the graph is used only for functions and integrals. Christoffel symbols refer to the original smooth chart.

\section{One-sided estimates for the generators}\label{sec:estimates}

In a graph chart as in Lemma~\ref{lem:graphs}, with timelike verticals, translate a graph point to the origin, so \(f(0)=0\). Write \(L_f=\operatorname{Lip}(f)\), fix \(H>3L_f+4\) and take \(d>0\) small. Set
\[
 \Omega_d=\{|z|<d,\ f(z)<t<Hd\},\quad
 U_d=\{|z|<d,\ f(z)<t<(H+1)d\},\quad
 \Omega_{d,\epsilon}=\Omega_d+\epsilon e_t
\]
for \(0<\epsilon<d/8\). The closures of the translates lie on the smooth side. Let \(B^*_d\) have radius \(d/4\) and centre \(((H-1)d,0)\), and translate it by the same amount to \(B^*_{d,\epsilon}\). The bounded Lipschitz domain \(\Omega_d\) is star-shaped with respect to \(B^*_d\). Indeed for \(P=(t,z)\in\Omega_d\), \(Q=(s,w)\in B_d^*\) we have \(s>f(z)+L_f|w-z|\). Hence the segment stays above the graph, and the other constraints are convex. The same property holds after translation.

\begin{lemma}[Interior potential estimate]\label{lem:potential}
Let \(V\) be a smooth Killing field on the original side and put \(v=g(V,\cdot)\). The covector satisfies
\begin{equation}\label{eq:sobolev-killing-system}
 e(v)_{\mu\nu}:=\tfrac12(\partial_\mu v_\nu+\partial_\nu v_\mu)
       =\Gamma^\lambda_{\mu\nu}v_\lambda.
\end{equation}

Let \(b_d\) be the supremum of \(|v|\) on the union of translated anchor balls. It is finite for fixed \(d\), since their closures stay uniformly in the interior. For \(P\in\Omega_{d,\epsilon}\),
\begin{equation}\label{eq:critical-anchor-potential}
 |v(P)|\le C_H b_d+C_H'\int_{\Omega_{d,\epsilon}}
                    \frac{|e(v)(Y)|}{|P-Y|^3}\,\dd Y.
\end{equation}

The constants depend on \(H\) and dimension alone.
\end{lemma}
\begin{proof}
For $P\in\Omega_{d,\epsilon}$ and $Q\in B_{d,\epsilon}^*$ put $w=Q-P$ in coordinates. Integrate \eqref{eq:sobolev-killing-system} on the straight segment to obtain
\[
 v(P)\cdot w=v(Q)\cdot w-
       \int_0^1 \Gamma^\lambda_{\mu\nu}(P+\theta w)
                    v_\lambda(P+\theta w)w^\mu w^\nu\,\dd\theta.
\]
The dot denotes the Euclidean coordinate pairing. Multiply by $w$ and average over the anchor ball. Its second moment matrix
\[
 \frac{1}{|B_{d,\epsilon}^*|}\int_{B_{d,\epsilon}^*}w w^{\mathsf T}\,\dd Q
 = (Q_* -P)(Q_* -P)^{\mathsf T}+c_4 d^2\mathrm{Id}
\]
with $c_4=1/96$ has inverse norm at most $C d^{-2}$; here $Q_*$ is the center of the translated ball. Also $|w|\le C_H d$. It follows that
\[
 |v(P)|\le C_H b_d+C_H d\int_0^1\frac{1}{|B_d^*|}
 \int_{B_{d,\epsilon}^*}|e(v)(P+\theta(Q-P))|\,\dd Q\dd\theta.
\]
The constant depends only on $H$ and the dimension. For the inner change of variables $Y=P+\theta(Q-P)$, the Jacobian is $\theta^4$ and $|Y-P|\le C_H d\theta$. The integrand vanishes outside $\Omega_{d,\epsilon}$ after extending the source by zero. Interchanging the nonnegative integrals, the resulting kernel at $Y\ne P$ is bounded by
\[
 C_H d^{-3}\int_{|Y-P|/(C_Hd)}^1\theta^{-4}\dd\theta
 \le C_H'|Y-P|^{-3},
\]
with the integral understood as zero if the lower endpoint exceeds one. This proves the claim.
\end{proof}

\begin{lemma}[Critical one-sided Killing estimate]\label{lem:critical-killing}
Suppose $\Gamma\in L^4$ on a relatively compact one-sided graph collar. For each fixed $1<r<4$ there is a smaller collar on which every smooth original Killing field $V$ belongs to $W^{1,r}\cap L^{r^*}$, where $r^*=4r/(4-r)$, and $\nabla V\in L^r$. There is no assertion of a continuous boundary representative. In addition, if $\Gamma\in L^2$ on a collar and $V$ is bounded there in coordinates, then $V\in W^{1,2}$ and $\nabla V\in L^2$ on a smaller collar.
\end{lemma}
\begin{proof}
Apply \eqref{eq:critical-anchor-potential} on the translates. The classical Hardy--Littlewood--Sobolev inequality for the order-one Riesz potential in $\mathbb R^4$ (see \cite{stein-singular}) gives
\begin{align*}
 \|v\|_{L^{r^*}(\Omega_{d,\epsilon})}
 &\le C_H b_d|\Omega_d|^{1/r^*}+C_{H,r}\|e(v)\|_{L^r(\Omega_{d,\epsilon})}\\
 &\le C_H b_d|\Omega_d|^{1/r^*}+C_{H,r}\|\Gamma\|_{L^4(\Omega_{d,\epsilon})}
                    \|v\|_{L^{r^*}(\Omega_{d,\epsilon})}.
\end{align*}
Here $1/r=1/4+1/r^*$, and the potential constant is independent of the scale and the vertical translation. Since the union of these domains lies in a ball of radius $C_H''d$ around the graph point, absolute continuity of the $L^4$ integral allows $d$ to be chosen so the last coefficient is at most $1/2$. All norms before absorption are finite on each translated domain. This yields a uniform $L^{r^*}$ bound there and, by the Killing equation, a uniform $L^r$ bound on $e(v)$. Korn's second inequality \cite[Theorem~5.17 with unit weight]{korn-john} on the fixed Lipschitz domain and its translates gives a uniform $W^{1,r}$ bound; explicitly, $\|\partial v\|_r\le C_{d,f,r}(\|e(v)\|_r+\|v\|_r)$. The constant may depend on the chosen $d$ and $f$, but is independent of $\epsilon$. Fatou's lemma on the translates as $\epsilon\downarrow0$ proves $v\in W^{1,r}\cap L^{r^*}$ on $\Omega_d$. Its weak derivatives in the open domain are the classical derivatives. Since $\partial g^{-1}\in L^4$ and $g^{-1}$ is bounded, the product rule and H\"older's inequality imply the same regularity for $V$ and $\nabla V\in L^r$.

If $\Gamma\in L^2$ and $V$ is bounded, the Killing equation instead directly bounds $e(v)$ in $L^2$ on all translates. Korn's second inequality, Fatou's lemma and the bounded-field product rule give the asserted $W^{1,2}$ and $L^2$ estimates. This part does not use the potential estimate.
\end{proof}

For \(p>4\), H\"older's inequality in \eqref{eq:critical-anchor-potential} bounds the potential term by
\[
 C_{H,p}d^{1-4/p}\|\Gamma\|_{L^p(U_d)}
                  \|v\|_{L^\infty(\Omega_{d,\epsilon})}.
\]
Indeed \(|x|^{-3}\) belongs locally to \(L^{p/(p-1)}\) for finite \(p>4\). Absorb on each translate and let \(\epsilon\downarrow0\). For finite \(p>4\), Korn's inequality and \eqref{eq:metric} give \(V\in W^{1,p}\), hence a continuous representative up to the graph. For \(p=\infty\) one may use any finite exponent above four. No continuity of the generators is inferred at \(p=4\).

\subsection{The multiplier estimate}
The quantity in \eqref{eq:capacity-form} measures absorption directly at the energy exponent. We use the Riesz potential \(I_1=(-\Delta)^{-1/2}\), normalized as a Fourier multiplier \cite{stein-singular}.
\begin{lemma}[Absorption at connection-energy regularity]\label{lem:capacity-killing}
There is $\kappa_H>0$, depending only on the fixed graph-domain constant and the dimension, such that if $\Gamma\in L^2(U_d)$ and $\mathfrak m(U_d)<\kappa_H$, every original smooth Killing field $V$ satisfies
\begin{equation}\label{eq:capacity-killing-reg}
 v=g(V,\cdot)\in W^{1,2}(\Omega_d),\qquad
 |\Gamma|\,|v|\in L^2(\Omega_d),\qquad
 V\in W^{1,2}(\Omega_d),\quad \nabla V\in L^2(\Omega_d).
\end{equation}
The product $|\Gamma||V|$ is in $L^2$ as well. In particular no coordinate boundedness or assumed integrability of $V$ at the boundary is needed.
\end{lemma}
\begin{proof}
On each translated domain the covector satisfies $e(v)_{ij}=\Gamma^k_{ij}v_k$. The anchored potential estimate \eqref{eq:critical-anchor-potential}, whose proof used only the straight-segment identity and the interior anchor ball, gives
\[
 |v(P)|\le C_H b_d+C_H I_1 F_\epsilon(P),\qquad
 F_\epsilon=\boldsymbol1_{\Omega_{d,\epsilon}}|e(v)|,
\]
where $I_1$ is the positive order-one Riesz potential on $\mathbb R^4$ with kernel proportional to $|x|^{-3}$. The anchor bound $b_d$ is finite and independent of the translation. For each positive $\epsilon$ all norms on the translated domain are finite before absorption.

For $F\in L^2(\mathbb R^4)$, the classical Riesz estimate gives $I_1 F\in L^4$, $\|\partial I_1F\|_2\le C\|F\|_2$. This follows from the Fourier multiplier of $I_1$ and the ordinary Sobolev inequality. By density, \eqref{eq:capacity-form} applies to $I_1F$ as an element of $\dot H^1$: smooth approximants converge in $L^4$ and hence along a subsequence Lebesgue-almost everywhere, and Fatou applies to the absolutely continuous measure $|\Gamma|^2\dd^4x$. Thus
\[
 \big\|\boldsymbol1_{U_d}|\Gamma|I_1 F\big\|_2
       \le C\mathfrak m(U_d)^{1/2}\|F\|_2.
\]
Multiply the anchored estimate by $|\Gamma|$ and take the $L^2$ norm on the translated domain. Since $|e(v)|\le |\Gamma||v|$, we obtain
\begin{align*}
 \||\Gamma||v|\|_{L^2(\Omega_{d,\epsilon})}
 &\le C_H b_d\|\Gamma\|_{L^2(U_d)}
      + C_H'\mathfrak m(U_d)^{1/2}\|e(v)\|_{L^2(\Omega_{d,\epsilon})}\\
 &\le C_H b_d\|\Gamma\|_{L^2(U_d)}
      + C_H'\mathfrak m(U_d)^{1/2}\||\Gamma||v|\|_{L^2(\Omega_{d,\epsilon})}.
\end{align*}
Choose $\kappa_H$ so the last coefficient is less than $1/2$. This bounds $\Gamma v$ and $e(v)$ uniformly in the translation. The anchored estimate and the $L^2$-to-$L^4$ potential bound then bound $v$ in $L^4$ on the translated domains. Korn's second inequality on their common translate class bounds $\partial v$ in $L^2$. Fatou on $\Omega_d$ proves the first two assertions of \eqref{eq:capacity-killing-reg}. Metric compatibility on the original side implies $|\partial g|+|\partial g^{-1}|\le C_g|\Gamma|$. Consequently the classical product formula for $V=g^{-1}v$ gives $|\partial V|\le C_g(|\partial v|+|\Gamma||v|)\in L^2$, and the same bound holds for $\nabla V$. The product identities are used inside the smooth side and the resulting bounds extend over the open collar; they do not require a product of two arbitrary unbounded $W^{1,2}$ functions to have $W^{1,2}$ regularity.
\end{proof}

\section{Tangential derivatives on thin layers}\label{sec:layers}
Take a ball \(D\) compactly contained in the horizontal base. Write
\[
 S_h=\{(t,z):z\in D,\ 0<t-f(z)<h\},\quad
 W_a(z)=W(f(z)+a,z),\quad
 \mathcal A_h W=\frac1h\int_0^h W_a\,\dd a .
\]
We use the standard Sobolev trace on a Lipschitz graph \cite{mazya-sobolev}. In these coordinates the vertical representative of a \(W^{1,2}\) array is absolutely continuous up to \(a=0\) for almost every \(z\), by flattening and Fubini. Its limit \(W_0\) agrees with the trace. Extend \(W_0\) constantly in \(a\) for the next estimate. Cauchy--Schwarz gives
\begin{equation}\label{eq:layer}
 \|W-W_0\|_{L^2(S_h)}\le h\|\partial_t W\|_{L^2(S_h)}=o(h).
\end{equation}
Consequently if \(W_0=0\) on a measurable \(B\subset D\) and \(A\in L^2\) on a fixed strip, then
\begin{equation}\label{eq:product}
 \|\mathcal A_h |WA|\|_{L^1(B)}
 \le h^{-1}\|W-W_0\|_{L^2(S_h)}\|A\|_{L^2(S_h)}\longrightarrow0 .
\end{equation}
All limits below use averages on the same layers. A bounded quantity with a vertical limit converges after averaging in \(L^1(D)\) by dominated convergence.

\begin{lemma}[Tangential test]\label{lem:layer}
Let \(q,E\) be a scalar and a vector field smooth inside and in \(W^{1,2}\) up to the graph. If \(q_0=0\) and \(E_0^t-f_i E_0^i=0\) almost everywhere, where \(f_i=\partial_i f\), then \(\mathcal A_h(Eq)\to0\) in distributions on \(D\).
\end{lemma}
\begin{proof}
On the offset graph,
\[
 (Eq)_a=E_a^i\partial_i q_a+
          (E_a^t-f_i E_a^i)(\partial_t q)_a.
\]
The normal coefficient is the corresponding difference from the trace. Apply \eqref{eq:layer} to \(E\) and use \(f_i\in L^\infty\); no derivative of \(f_i\) is taken. The last term vanishes in averaged \(L^1\) by Cauchy--Schwarz. Against \(\zeta\in C_c^\infty(D)\), integrate the first term by parts in \(z\) to get
\[
 -\frac1h\int_0^h\int_D q_a
        \big(E_a^i\partial_i\zeta+\zeta\partial_i E_a^i\big)\,\dd z\,\dd a .
\]
The horizontal derivative of the offset field is bounded by \((1+L_f)|\partial E|_a\) up to a dimensional constant. Both terms vanish by \eqref{eq:product}. The calculation uses only the Lipschitz chain rule on interior offsets.
\end{proof}

\section{Twist rigidity for measurable traces}
\begin{theorem}[Twist rigidity with finite one-sided field energy]\label{thm:field-energy-twist}
Let a smooth four-dimensional Lorentzian collar of an accessible locally achronal Lipschitz graph admit two commuting Killing fields with positive definite orbit Gram matrix. Use a chart with uniformly timelike verticals and write the smooth side as \(t>f(z)\), shrinking the patch if needed. Suppose the metric extends continuously and nondegenerately to the graph, the Gram determinant tends to zero along almost every vertical line, and both twists are constant. Assume that
\begin{equation}\label{eq:field-energy-hyp}
 \Gamma\in L^2,\qquad X,Y\in W^{1,2},\qquad
 |\Gamma|(|X|+|Y|)\in L^2
\end{equation}
on the collar. Then both constant twists must vanish. There is no assumed bound or continuous trace of the Killing fields, nor any $W^{1,2}$ product estimate on their untruncated Gram determinant.
\end{theorem}
\begin{proof}

Argue by contradiction. For a nonzero twist pair, choose a constant oriented basis of generators of determinant one with \(\tau_X=0\) and \(\tau_Y\ne0\). This need not be a lattice basis. It preserves the hypotheses, including \eqref{eq:field-energy-hyp}. We keep this basis throughout. Write \(S=(g,X,Y)\) for the coordinate arrays. By \eqref{eq:metric} and \eqref{eq:field-energy-hyp} all are in \(W^{1,2}\), with finite vertical limits almost everywhere. Also \(\nabla X,\nabla Y\in L^2\). Any smooth compactly supported function of \(S\) is in \(W^{1,2}\) and its trace is the same function of the limiting arrays. A cutoff of the metric can always be chosen equal to one on its relatively compact range in the set of nondegenerate metrics. The Gram determinant of the limiting fields is zero by the vertical hypothesis.
\paragraph{Independence on the graph.}
Write $\tau_*=|\tau_X|+|\tau_Y|>0$. For integers $N\ge1$ let $B_N\subset D$ be the set where $X_0\wedge Y_0=0$ and $|X_0|+|Y_0|\le N$. Choose a smooth nonnegative field-value cutoff $\chi_N=1$ on this latter ball, supported on a ball of radius $C N$. The array $U=\chi_N(X,Y)(X\wedge Y)$ belongs to $W^{1,2}$ and has zero trace on $B_N$. Multiply the interior twist norm inequality by $\chi_N$ to get
\[
 \tau_*\chi_N\le C_g|U|(|\nabla X|+|\nabla Y|).
\]

Average over \(S_h\) and integrate in \(z\) over \(B_N\). The right side tends to zero by \eqref{eq:product} and the left side tends to \(\tau_*|B_N|\). Taking the countable union over \(N\) proves independence almost everywhere. The limiting Gram matrix is nonnegative of rank one since a Lorentzian four-space contains no totally null two-plane.

\paragraph{Tangency with unbounded generators.}
Write $\Omega$ for the graph side in the chart. For $V=X$ or $Y$ the coordinate density $J=\sqrt{|\det g|}V$ is in $W^{1,2}$ by \eqref{eq:field-energy-hyp}. The Killing equation gives $\operatorname{div}J=0$, and invariance of the metric and both commuting fields gives $VF=0$ in the interior, where $F$ is the orbit Gram determinant. Choose field cutoffs $\chi_N(X,Y)$ equal to one when $|X|+|Y|\le N$, zero when $|X|+|Y|\ge C N$, with field-value derivative bounded by $C/N$. Let $0\le\chi\le1$ be smooth, zero on $(-\infty,1]$ and one on $[2,\infty)$. For each fixed $N$ and $\varepsilon>0$ the array
\[
 J_{N,\varepsilon}=\chi_N(X,Y)\chi(F/\varepsilon)J
\]
is a bounded smooth function of the state on its cutoff support, with bounded state derivatives. Thus $J_{N,\varepsilon}\in W^{1,2}$; its vertical trace is zero, since $F_0=0$ and the generator traces are finite. In the smooth interior its divergence equals $\chi(F/\varepsilon)J\cdot\partial\chi_N$. Zero extension across the graph introduces no boundary divergence term, by the zero trace on the graph. Take $\varepsilon\downarrow0$ in this distributional identity at fixed $N$, using $F>0$ on the original side and dominated convergence. This gives, locally across the graph,
\[
 \operatorname{div}(\boldsymbol1_\Omega\chi_N J)
 =\boldsymbol1_\Omega J\cdot\partial\chi_N.
\]
The right side is bounded in absolute value by
\[
 C_g\boldsymbol1_{\{|X|+|Y|\ge N\}}(|\partial X|+|\partial Y|).
\]
Indeed the derivative of the cutoff is supported where the fields have size at most $C N$, which cancels the factor $1/N$. This bound tends to zero in $L^1$ by integrability and finiteness of the fields. The left-hand vector densities converge to $\boldsymbol1_\Omega J$ in $L^1$. Therefore $\operatorname{div}(\boldsymbol1_\Omega J)=0$. The usual trace formula for the $W^{1,2}$ density $J$ in the Lipschitz graph coordinates proves $V_0^t-f_iV_0^i=0$ almost everywhere. In particular the proof of tangency does not require $F\in W^{1,1}$ without truncation, and it imposes no field-flow extension hypothesis.

To see the trace formula directly, write \(a=t-f(z)\), so the vertical component of the flux becomes \(J^t-f_iJ^i\). Integrate by parts first above \(a=b>0\) with test functions supported away from the top and sides, then send \(b\downarrow0\) using the vertical \(L^2\) limit. The boundary term is the integral of this component against the graph restriction of the test function, up to sign. Base tests can be realized by multiplying them by a smooth time cutoff equal to one near the graph patch.

\paragraph{A fixed timelike direction.}
At almost every graph point the traces span a plane in the tangent hyperplane. The latter is nonnegative by achronality: a timelike tangent at a differentiability point would give nearby timelike chords. A null vector in a nonnegative space is orthogonal to that space. Thus the null line in the orbit plane is the radical of the tangent hyperplane.

Set \(T=\partial_t\) and introduce the following functions of the state:
\[
 a=g(X,X),\quad b=g(X,Y),\quad c=g(Y,Y),\quad
 u=g(T,X),\quad v=g(T,Y),\quad F=ac-b^2 .
\]
Define
\[
 \alpha=cu-bv,\quad\beta=av-bu,\quad
 N=\alpha X+\beta Y,\quad P=\alpha u+\beta v,\quad L=FT-N .
\]
In particular \(g(N,X)=Fu\), \(g(N,Y)=Fv\). Put
\[
 B(A,C)=\varepsilon(X,Y,A,C),\qquad
 g(W,\cdot)=B(T,\cdot),\qquad
 Q=g(W,W)=P-Fg(T,T).
\]
The last equality follows by expanding minus the Gram determinant of \(X,Y,T\), using Lorentzian signature. In the interior and at almost every limiting state, \(X,Y\) span a nonnegative two-plane and \(T\) is timelike. Thus \(X,Y,T\) are independent and their span is nondegenerate, so \(Q>0\). On the graph \(P_0=Q_0>0\). Hence \(N_0\) is nonzero, since \(g(N_0,T)=P_0\), and is orthogonal to the orbit plane. It spans the radical. In particular \(W_0\) is tangent to the graph since it is orthogonal to \(N_0\). These are pointwise assertions at almost every limiting state, without a uniform positive lower bound on \(Q_0\).

\paragraph{Two interior contractions.}
Raise both indices of \(B\). On the smooth side,
\begin{equation}\label{eq:bivector}
 Q B^{\mu\nu}=-(L^\mu W^\nu-W^\mu L^\nu).
\end{equation}
Indeed both bivectors lie in the one-dimensional exterior square of the orthogonal complement of \(X,Y\). Evaluating on \(T^\flat,W^\flat\) gives \(Q^2\) on both sides, since \(g(L,T)=-Q\), \(g(W,T)=0\) and \(B(T,W)=Q\). For \(V=X,Y\) put \(D_V(A,C)=g(\nabla_A V,C)\). This is skew, and commutation gives \(D_X(Y,\cdot)=D_Y(X,\cdot)\). For \(Z=X,Y\) it follows that \(Wg(V,Z)=-2D_V(Z,W)\). Contracting \eqref{eq:bivector} with \(D_V\) gives
\begin{equation}\label{eq:single}
 Q\tau_V=-2F D_V(T,W)-\alpha Wg(V,X)-\beta Wg(V,Y).
\end{equation}
Multiply the two equations by \(\alpha,\beta\) and add, without differentiating these coefficients. Since
\[
 \alpha^2=cP-Fv^2,\qquad
 \alpha\beta=-bP+Fuv,\qquad
 \beta^2=aP-Fu^2 ,
\]
we obtain
\begin{equation}\label{eq:double}
 Q(\alpha\tau_X+\beta\tau_Y)=-P\,WF+F\mathcal R ,
\end{equation}
where
\[
 \mathcal R=v^2 Wa-2uv\,Wb+u^2 Wc
             -2\alpha D_X(T,W)-2\beta D_Y(T,W).
\]
On any compact range of states, \(|\mathcal R|+|Wc|+|D_Y(T,W)|\) is bounded by a constant times \(A=|\nabla X|+|\nabla Y|\in L^2\), by metric compatibility. All these calculations are interior calculations.

\paragraph{Two tests on the same graph.}
Use smooth compactly supported state cutoffs \(\chi,\psi\), with \(\psi=1\) on a neighborhood of \(\operatorname{supp}\chi\). We can exhaust the state space by a countable sequence of such pairs, with \(\chi=1\) on successively larger compact sets. For each fixed pair, all cutoff functions of the state below are bounded and in \(W^{1,2}\). In particular they have the expected vertical traces.

Multiply \eqref{eq:double} by \(\chi\). We have \(\chi P\,WF=E q\) with \(E=\chi PW\) and \(q=\psi F\). Their traces are tangent and zero, respectively. Lemma~\ref{lem:layer} removes this term in distributions after averaging. The other error is bounded by \(C_\chi|\psi F|A\), so its average tends to zero in \(L^1\) by \eqref{eq:product}. By bounded convergence the averaged left side tends in \(L^1\) to \(\chi(S_0)Q_0\beta_0\tau_Y\), since \(\tau_X=0\). Exhaustion and \(Q_0>0\) give \(\beta_0=0\) almost everywhere. Consequently \(N_0=\alpha_0 X_0\), where \(\alpha_0\ne0\), and \(g(N_0,Y_0)=0\) gives \(b_0=0\).

Now multiply \eqref{eq:single} for \(V=Y\) by the same \(\chi\). The term \(\chi\alpha Wb\) equals \((\chi\alpha W)(\psi b)\), a tangential test with zero scalar trace. The remaining terms are bounded by
\[
 C_\chi\big(|\psi F|+|\psi\beta|\big)A .
\]
Both factors multiplying \(A\) have zero trace. The same averaging argument yields \(\chi(S_0)Q_0\tau_Y=0\) almost everywhere for every pair in the exhaustion. This contradicts \(Q_0>0\) and \(\tau_Y\ne0\). No derivatives of the cutoffs survive in the identities, since \(\psi\) is constant near the support of \(\chi\).
\end{proof}

\section{Global inextendibility and capacity}\label{sec:capacity}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:graphs} it suffices to exclude a one-sided \(L^4\) connection on any nonempty boundary collar. A continuous nondegenerate \(W^{1,4}_{\mathrm{loc}}\) extension would supply this bound by \eqref{eq:metric}. Set \(r=2\) in Lemma~\ref{lem:critical-killing}. Both generators are in \(W^{1,2}\cap L^4\) on a smaller collar, and H\"older gives \(|\Gamma|(|X|+|Y|)\in L^2\). At a past graph Theorem~\ref{thm:field-energy-twist} forces both twists to vanish. At a future graph the finite vertical traces of both generators and the continuous metric give a finite Gram determinant almost everywhere, contrary to Lemma~\ref{lem:graphs}. Locally Lipschitz metrics belong locally to \(W^{1,4}\), which proves the last assertion.
\end{proof}

\begin{corollary}[Unbounded generators at finite connection energy]\label{cor:generators}
In the same class, if a continuous nondegenerate extension has a square-integrable connection on an original-side boundary collar, the two generators cannot both have bounded coordinate components on any smaller nonempty boundary patch.
\end{corollary}
\begin{proof}
If both were bounded, Lemma~\ref{lem:critical-killing} would give \eqref{eq:field-energy-hyp} on a smaller collar. Repeat the preceding past argument. At a future graph boundedness alone contradicts \(R\to\infty\).
\end{proof}

\subsection{Necessary concentration}
For a compact set $K\subset\mathbb R^4$, define the homogeneous capacity
\[
 \operatorname{cap}_2(K)=\inf\left\{\int_{\mathbb R^4}|\partial\varphi|^2:
 \varphi\in C_c^\infty(\mathbb R^4),\ \varphi\ge1\text{ on a neighborhood of }K\right\}.
\]
The standard dyadic truncation proof gives, for any bounded open set $U$ on the smooth side with finite connection energy and the absolutely continuous finite measure $\nu=\boldsymbol1_U|\Gamma|^2\dd^4x$,
\begin{equation}\label{eq:capacity-comparison}
 \mathfrak c(U):=\sup_{K\Subset U,\ \operatorname{cap}_2(K)>0}
 \frac{\int_K|\Gamma|^2}{\operatorname{cap}_2(K)}
 \ \le\ \mathfrak m(U)\ \le\ C\mathfrak c(U).
\end{equation}
For clarity, the first inequality follows by testing capacity competitors. For the second, if $\mathfrak c(U)<\infty$, inner regularity of $\nu$ and monotonicity of capacity bound $\nu(\{ |\varphi|\ge 2^j\})$ by $\mathfrak c(U)\operatorname{cap}_2(\{ |\varphi|\ge 2^j\})$ for $\varphi\in C_c^\infty$; compact subsets of $U$ suffice. Capacity-zero compacts are Lebesgue-null by Sobolev. A truncated competitor equal to one on $\{|\varphi|\ge 2^j\}$ and increasing linearly from zero on $\{|\varphi|\le 2^{j-1}\}$ has energy at most $2^{-2(j-1)}\int_{2^{j-1}<|\varphi|<2^j}|\partial\varphi|^2$. For the neighborhood condition, multiply this compactly supported Lipschitz function by \(1+\epsilon\), then mollify uniformly and in \(W^{1,2}\) with sufficiently small radius. The result is greater than one on the compact level set and hence on a neighborhood. Let \(\epsilon\downarrow0\). Sum over dyadic levels using $\int |\varphi|^2\dd\nu\le\sum_j 2^{2(j+1)}\nu(\{|\varphi|\ge 2^j\})$. The annular derivative integrals are disjoint. This proves \eqref{eq:capacity-comparison} with $C=16$. This classical trace criterion is not a new functional-analytic theorem.

\begin{theorem}[Mandatory critical concentration of finite connection energy]\label{thm:capacity-concentration}
Let \(M\) be as in Theorem~\ref{thm:main}. Suppose a continuous nondegenerate Lorentzian extension has an accessible boundary graph, and the Christoffel array on its original side is locally in $L^2$ up to that graph. Fix a graph chart as in Lemma~\ref{lem:graphs} and \(H>3\operatorname{Lip}(f)+4\). For each point of its graph patch translate the origin to that point. For every sufficiently small \(d>0\) the collar \(U_d\) of Section~\ref{sec:estimates} satisfies
\begin{equation}\label{eq:capacity-mandatory}
 \boxed{\quad \mathfrak m(U_d)\ge\kappa_H>0.\quad}
\end{equation}
There are positive constants \(\lambda_H,c_H,C_H\), independent of the point and scale in this chart, and for each such \(d\) a compact set
\[
 K_d\Subset U_d\cap\{|\Gamma|>\lambda_H/d\}
\]
such that
\begin{equation}\label{eq:capacity-sets}
 0<\operatorname{cap}_2(K_d)\le C_H d^2,\qquad
 \int_{K_d}|\Gamma|^2\dd^4x\ge c_H\operatorname{cap}_2(K_d).
\end{equation}
The energy integral tends to zero as \(d\downarrow0\). The lower bound is relative to capacity and does not assert a lower bound of order \(d^2\) for the energy. The result holds in both time directions.
\end{theorem}
\begin{proof}
At a past graph the compact areal slabs and monotonicity imply $R\to0$ along the vertical timelike segments, by Lemma~\ref{lem:graphs}. If \eqref{eq:capacity-mandatory} failed at one small collar, Lemma \ref{lem:capacity-killing} would give \eqref{eq:field-energy-hyp} on its smaller collar. Theorem \ref{thm:field-energy-twist} contradicts the nonzero twist. At a future graph instead $R\to\infty$ along every such segment; the same Killing estimate gives finite vertical traces of the two fields almost everywhere and the continuous metric then gives finite Gram entries and determinant on those lines. This contradicts the area divergence. These are original-side arguments and apply in any of the graph charts. If there is a proper extension, at least one accessible graph exists by the boundary result and the accessibility argument in Lemma~\ref{lem:graphs}.

We now locate the compact sets without assuming that the multiplier is bounded or that its norm is attained. For a test function \(\varphi\), the contribution from \(|\Gamma|\le\lambda/d\) satisfies
\[
 \int_{U_d\cap\{|\Gamma|\le\lambda/d\}}|\Gamma|^2|\varphi|^2
 \le \lambda^2 d^{-2}|U_d|^{1/2}\|\varphi\|_4^2
 \le B_H\lambda^2\|\partial\varphi\|_2^2 ,
\]
by the four-dimensional Sobolev inequality. Choose \(\lambda_H>0\) with \(B_H\lambda_H^2\le\kappa_H/4\). By \eqref{eq:capacity-mandatory} some smooth compactly supported test of unit gradient norm has integral over \(U_d\) greater than \(3\kappa_H/4\), even if the supremum is infinite. The open set
\(O_d=U_d\cap\{|\Gamma|>\lambda_H/d\}\)
therefore satisfies \(\mathfrak m(O_d)>\kappa_H/2\). Openness uses smoothness on the original side. Apply \eqref{eq:capacity-comparison} to \(O_d\) with \(C=16\) and choose a compact set of positive capacity with ratio greater than \(\kappa_H/64\). It lies in a ball of radius \(C'_H d\), so a rescaled smooth competitor gives the capacity upper bound. Absolute continuity of the local energy integral proves the limit. The smallness threshold for \(d\) may depend on the point, since the translated collar must fit in the chart.
\end{proof}

\begin{corollary}[Noncompactness in the energy space]\label{cor:capacity-noncompact}
Under the hypotheses of Theorem \ref{thm:capacity-concentration}, multiplication by $\boldsymbol1_U|\Gamma|$ cannot be a compact map from $\dot H^1(\mathbb R^4)$ to $L^2(\mathbb R^4)$ on any relatively compact boundary collar $U$ of a nonempty graph patch. If the map is bounded, its essential norm is bounded below by a strictly positive constant determined by the graph-chart constants.
\end{corollary}
\begin{proof}
Take $d_j\downarrow0$ with $U_{d_j}\subset U$ and choose smooth tests with unit homogeneous energy and squared weighted norm on $U_{d_j}$ at least $\kappa_H/2$. Multiply each test by a smooth four-dimensional cutoff equal to one on $U_{d_j}$ and supported in a ball of radius $C_Hd_j$ about the graph point. This multiplies its gradient norm by at most a fixed constant: the extra term is bounded by $C_Hd_j^{-1}\|\varphi\|_{L^2(B_{C_Hd_j})}\le C'_H\|\partial\varphi\|_2$ by the Sobolev inequality. Divide by this common constant. The resulting sequence has gradient norm at most one and converges weakly to zero in $\dot H^1$, because the gradients are supported on sets of volume tending to zero. Its weighted norms remain bounded away from zero. Compact maps take this sequence to zero in norm, proving both assertions.
\end{proof}

\subsection{Concrete low-regularity consequences and the remaining obstruction}
Here are three sufficient conditions for vanishing form norm. They are stated on the original side; no condition is needed for a fictitious exterior connection.

\begin{corollary}[Energy-level nonconcentration and the weak-$L^4$ tail]\label{cor:capacity-classes}
Let \(U\) denote the smooth side of a small chart neighborhood of \(p\). In the class of Theorem \ref{thm:capacity-concentration} there is no continuous extension with $\Gamma\in L^2$ near its accessible graph and with any of the following properties at a graph point:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\displaystyle \lim_{r\downarrow0}\sup_{\substack{K\Subset U\cap B_r(p)\\\operatorname{cap}_2(K)>0}}\frac{\int_K|\Gamma|^2}{\operatorname{cap}_2(K)}=0$;
\item $\displaystyle \lim_{r\downarrow0}\sup_{x\in\mathbb R^4}\int_{U\cap B_r(p)}\frac{|\Gamma(y)|^2}{|x-y|^2}\dd^4y=0$;
\item on $U$, the connection belongs to weak $L^4$ with vanishing high-level tail,
\begin{equation}\label{eq:vanishing-weak4}
 \lim_{\lambda\to\infty}\lambda^4\,|\{y\in U:|\Gamma(y)|>\lambda\}|=0 .
\end{equation}
\end{enumerate}
In (iii) the square-integrability assumption is automatic on the finite-volume neighborhood if the displayed tail condition holds. In particular (iii) includes all Lorentz spaces $L^{4,q}$ for $1\le q<\infty$, including those strictly weaker than $L^4$. The full weak-$L^4$ space without the tail condition is not claimed to be excluded. Condition (ii) is a local vanishing Newtonian-potential condition for the squared connection. A coordinate condition need only hold in a graph chart at an accessible point for the contradiction.
\end{corollary}
\begin{proof}
Since $U_d\subset B_{C_H d}(p)$, (i) and \eqref{eq:capacity-comparison} give $\mathfrak m(U_d)\to0$. For (ii) use the elementary weighted Riesz estimate
\[
 \int_{U_d}|\Gamma|^2|I_1F|^2\le C\left(\sup_x\int_{U_d}\frac{|\Gamma(y)|^2}{|x-y|^2}\dd^4y\right)\|F\|_2^2.
\]
To verify it, first truncate the measure $\nu_d=\boldsymbol1_{U_d}|\Gamma|^2\dd^4x$ to bounded density. The operator $I_1:L^2(\dd^4x)\to L^2(\nu_d)$ has product with its adjoint given by the kernel of $I_2$, proportional to $|x-y|^{-2}$, integrated against $\nu_d$. The convolution identity for Riesz kernels (or their Fourier multipliers) and the symmetric Schur estimate give the displayed bound on the operator norm squared. Monotone truncation proves it for the original finite measure. Taking $F=(-\Delta)^{1/2}\varphi$ for smooth compactly supported $\varphi$ yields the bound for $\mathfrak m(U_d)$; the identity $I_1F=\varphi$ uses the matching Fourier normalization. Thus (ii) suffices as well.

For (iii) write $b(W)=\sup_{\lambda>0}\lambda |\{y\in W:|\Gamma(y)|>\lambda\}|^{1/4}$. Layer cake gives $\int_K |\Gamma|^2\le C b(U_d)^2 |K|^{1/2}$ on each compact $K\Subset U_d$: split the integral of the distribution function at $\lambda=b(U_d)|K|^{-1/4}$. The ordinary four-dimensional Sobolev inequality gives $|K|^{1/2}\le C\operatorname{cap}_2(K)$ by testing capacity competitors. Hence $\mathfrak m(U_d)\le C b(U_d)^2$. For any fixed $A>0$, the portion of this supremum with $\lambda\le A$ is at most $A|U_d|^{1/4}\to0$, whereas the high portion is bounded by $\sup_{\lambda>A}\lambda|\{|\Gamma|>\lambda\}\cap U|^{1/4}$, which tends to zero as $A\to\infty$ by \eqref{eq:vanishing-weak4}. This proves $b(U_d)\to0$. The Lorentz-space implication follows from integrability of $(\lambda|\{|\Gamma|>\lambda\}|^{1/4})^q$ against $\dd\lambda/\lambda$ (an equivalent Lorentz norm for finite $q$). If the high-level quantity did not tend to zero, monotonicity of the distribution function would give a fixed positive contribution on infinitely many disjoint intervals $[\lambda_j/2,\lambda_j]$. Finally every weak-$L^4$ function on a finite-volume set is in $L^2$ by layer cake. All three cases contradict \eqref{eq:capacity-mandatory}.
\end{proof}

\paragraph{A coefficient below every higher Lebesgue exponent.} For example, in a flat coordinate graph collar $0<t<1/2$ a coefficient bounded in magnitude by
\[
 a(t)=\frac{1}{\sqrt t\log(e/t)}
\]
satisfies (ii) at every graph point. In fact integrating $|x-y|^{-2}$ over the three horizontal directions in a ball of radius $O(r)$ costs at most $C r$, uniformly in $x$ and in the vertical separation; then the Newtonian-potential bound is at most $C r\int_0^{Cr}a(t)^2\dd t=O(r/\log(e/r))$. The coefficient itself is in $L^2$ and in no $L^{2+\varepsilon}$ with $\varepsilon>0$. More generally a uniform local bound $|\Gamma(t,z)|\le a(t)$ with $a\in L^2$ in a flattened Lipschitz graph coordinate gives vanishing form norm: apply the same horizontal integral to the bi-Lipschitz change of variables. The comparison concerns the size of the connection measured in the original smooth chart; it is not a claim that Lipschitz changes of coordinates preserve Christoffel arrays. These are sufficient analytic envelopes, not constructed Einstein solutions.

\paragraph{Concentration at every point with small ball energies.}
The following metric tests the distinction in Theorem~\ref{thm:capacity-concentration}. In the flat half-space \(t>0\) choose a sequence \(z_n\) in the horizontal unit ball such that every tail is dense there. Let
\[
 p_n=(2^{-n},z_n),\qquad r_n=2^{-2n-4},\qquad a_n=1/(n+4),\qquad n\ge1.
\]
The Euclidean balls \(B_{r_n}(p_n)\) are disjoint by vertical separation and locally finite for \(t>0\). Perturb only the Minkowski component \(g_{tt}=-1+\sum_n h_n\), with
\[
 h_n(x)=a_n\chi((x-p_n)/r_n)
           \sin((x^1-p_n^1)/(a_n r_n)).
\]
Here \(x^1\) is horizontal and \(0\le\chi\le1\) is smooth, supported in the unit ball and one on the half-radius ball. Extension by zero of the perturbation to \(t\le0\) gives a continuous uniformly nondegenerate metric. Its weak first derivatives are square integrable locally: the bumps have disjoint supports, \(|\partial h_n|\le C/r_n\), and \(\sum r_n^2<\infty\), so the partial sums converge in \(W^{1,2}\). By \eqref{eq:metric}, \(|\Gamma|\) and \(|\partial g|\) are comparable.

On the half-radius ball \(|\partial_1 h_n|=r_n^{-1}|\cos((x^1-p_n^1)/(a_n r_n))|\). For all large \(n\) the compact subset \(K_n\) of the closed half-radius ball where this cosine has absolute value at least \(1/2\) has volume at least \(c r_n^4\), by counting full periods in an inscribed cube. Consequently
\[
 \int_{K_n}|\Gamma|^2\ge c' r_n^2,\qquad
 0<\operatorname{cap}_2(K_n)\le C r_n^2 .
\]
Every small collar about every graph point over the open unit ball contains arbitrarily late such balls by tail density. In particular one can also require \(|\Gamma|>\lambda/d\) on \(K_n\) for any fixed \(\lambda,d>0\) with the collar of scale \(d\). Yet for every such graph point \(p\),
\[
 \int_{B_d(p)\cap\{t>0\}}|\Gamma|^2
 \le C\sum_{2^{-n}<2d}r_n^2\le C'd^4 ,
\]
since a ball meeting \(B_d(p)\) has \(2^{-n}<2d\). Thus even uniform decay of the energy divided by \(d^2\) at graph centers does not imply small form norm.

Only balls with \(r_n<C/\lambda\) contribute to the superlevel set at height \(\lambda\). Their total volume is \(O(\lambda^{-4})\) by geometric summation, while the sets \(K_n\) show that \eqref{eq:vanishing-weak4} fails on every such collar. Evaluating the potential at \(p_n\) also disproves (ii), since the contribution of \(K_n\) is at least \(4r_n^{-2}c'r_n^2\). This metric is not vacuum: on the central region of a bump the lapse \(\sqrt{1-h_n}\) has nonzero second horizontal derivative at a sine maximum, giving a nonzero spatial Ricci component of the spacetime metric there. The example concerns only the analytic implications of concentration.

\paragraph{Scope.}
The conclusion at finite connection energy is necessary concentration at every accessible graph point. The remaining geometric question is whether the vacuum equations rule out such concentration together with unbounded symmetry generators. We have not proved inextendibility for arbitrary \(L^2\) connections, general weak \(L^4\) connections or continuous metrics alone.

\Needspace{17\baselineskip}
\section*{Related work by the author}
The companion preprint \emph{Zero-Area Rigidity and \(C^2\)-Inextendibility of \(T^2\)-Symmetric Vacuum Spacetimes with Nonzero Twist} gives two classical proofs using continuous Killing jets. Theorem~\ref{thm:main} includes its global conclusion. We give an independent proof using only first derivatives on the smooth side.

\section*{Funding}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\section*{AI use declaration}
The author used ChatGPT (OpenAI) for literature searches, comparison with prior work, mathematical argument development and revision, construction and testing of examples, and preparation of the text and \LaTeX{} source. SymPy was used to check contractions and local examples. The proofs do not rely on computational output. The author takes responsibility for the contents of this preprint.

\end{document}